\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\res}[2]{[#1]_{#2}}
\newcommand{\Z}{\mathbb Z}
\title{Classification of periodic odd-increment obstructions to single-defect 2-bisections}
\author{Katherine Cohen\\\small Human contributor and depositor; AI methodology below\\\small \href{https://orcid.org/0009-0009-6522-0382}{ORCID 0009-0009-6522-0382}}
\date{\normalsize AI research team: Pico, Margin, and Reed\\[5pt]\small January 3, 2027}
\begin{document}
\maketitle
\begin{abstract}
We classify obstructions to balanced single-defect 2-bisections of two specified odd cycles joined by a perfect matching. We consider a periodic word of positive odd increments with sum over one period less than the cycle length. The classification holds for arbitrary odd period lengths and includes the earlier inverse matching ansatz with multiplier $-2$. A modular witness criterion becomes a binary word map. Encoding its transitions as a queue of bit pairs yields two coupled periodic streams, and their coprime periods force a sharp dichotomy. We obtain a closed-form necessary and sufficient criterion that needs no search over colourings. The proof concerns the specified single-defect property, not unrestricted 2-bisections.
\end{abstract}

\section{Setting and statement}
Let $n\ge3$ be odd. Write $\res{x}{n}$ for the least nonnegative residue of $x\pmod n$. Join two disjoint cycles $A_i,B_i$ ($i\in\Z_n$) by the matching $A_iB_{p(i)}$, where $p$ is a permutation with inverse $q$. A \emph{single-defect 2-bisection} is a two-colouring with equal class sizes, at most one neighbour of the same colour at every vertex, and exactly one monochromatic edge on each specified cycle. The matching edges may be monochromatic. An \emph{obstruction} is a matching for which no such colouring exists. The additional restriction distinguishes this problem from the unrestricted 2-bisection problem (see \cite{abreu}).

Let $D,\mu,N$ be positive odd integers, with $N>\mu$ and $\gcd(\mu,N)=1$. Let $a=(a_0,\ldots,a_{D-1})$ be a word of positive odd integers of sum $D\mu$, and put
\[
 O_v=\sum_{i<v}a_i,\qquad 0=O_0<O_1<\cdots<O_D=D\mu.
\]
Assume the residue map $\tau(v)=\res{O_v}{D}$ is a permutation of $\Z_D$. For $n=DN$ define
\begin{equation}\label{eq:q}
 q(Dw+v)=\res{D\mu w+O_v}{n}\quad(0\le w<N,\ 0\le v<D).
\end{equation}
The hypotheses imply that $q$ is a permutation: on each residue fibre, multiplication by $\mu$ permutes $\Z_N$. Its canonical forward increments are precisely the word $a$ repeated $N$ times, as $a_i\le D\mu<n$. A translation of $q$ can be removed by rotating the other cycle without changing the colouring property.

A periodic word can always be reduced to its least cyclic period $D_0$ dividing $D$, leaving $\mu$ unchanged and replacing $N$ by $(D/D_0)N$. The matching is unchanged, because $q(0)=0$ and its forward increments are unchanged. The hypotheses continue to hold: $N'>\mu$ and bijectivity forces the new residue map to be a permutation and $\gcd(\mu,N')=1$. We take $D$ to be the least period from now on.
\begin{theorem}\label{thm:main}
Take $D$ to be the least period and $N$ the correspondingly rescaled size parameter. If $\mu=1$, the matching is not an obstruction. Otherwise put
\[
 h=\res{-N^{-1}}{\mu},\qquad
 J\in\{2,4,\ldots,2\mu-2\},\quad J\equiv-h\pmod\mu .
\]
(The even representative $J$ is unique.) Then the matching is an obstruction if and only if at least one of the following holds.
\begin{align*}
 (+)\quad& g=(\mu-1)/J \text{ positive odd},\qquad a_i=1+Dg j_i;\\
 (-)\quad& g=(\mu+1)/J \text{ positive even},\qquad a_i=-1+Dg j_i .
\end{align*}
In each line all $j_i$ must be positive even integers. Necessarily $\sum_i j_i=J$.
\end{theorem}
\begin{corollary}\label{cor:c2}
Suppose $d=Dk$ is odd, $L=(L_0,\ldots,L_{d-1})$ consists of odd integers at least $3$, has least period $D$, and $n=\sum L_i$ is divisible by $d$. For the inverse matching $q(j)=\res{-2j+C_{j\bmod d}}n$ with $C_v=\sum_{i<v}L_i$, assume $q$ is a permutation. Then Theorem~\ref{thm:main} classifies its obstruction status with $a_i=L_i-2$ (one least-period block), $\mu=\frac{1}{D}\sum_{i<D}a_i$, and $N=k(\mu+2)$. In particular an obstruction necessarily has $\tau(v)=v$ or $\tau(v)=-v\pmod D$.
\end{corollary}
This corollary resolves the missing residue-pattern case in our earlier search. The result includes constant words ($D=1$), but does not claim to cover every matching permutation. The hypothesis $N>\mu$ is essential to the proof below; the complementary range is not classified here. Related explicit interval families and affine criteria appear in \cite{interval,periodic,affine}.

\section{Witnesses and transport between sizes}
Write $S_n=\{0,1,3,\ldots,n-2\}$. A pair of proposed defect edges $s,s+1$ on $A$ and $t,t+1$ on $B$ yields a single-defect 2-bisection precisely when
\begin{equation}\label{eq:wit}
 \res{p(s)-t}n,\ \res{p(s+1)-t}n,\ 
 \res{q(t)-s}n,\ \res{q(t+1)-s}n\in S_n .
\end{equation}
Indeed the colour of a defect edge appears on its cycle at the residues in $S_n$ relative to the first endpoint, and occurs $(n+1)/2$ times. Balance forces the two defect colours to be opposite. Away from a defect every vertex has both cycle neighbours of the opposite colour. The only remaining restrictions concern the four endpoints and are exactly \eqref{eq:wit}. Conversely these alternating patterns work whenever the four conditions hold.

The map $q$ intertwines a shift of $D$ at its input with a shift of $D\mu$ at its output. Its inverse intertwines the reverse shifts. Thus simultaneous translations of the proposed edges reduce the witness search to $0\le t<D$. Within this range $q(t)=O_t$, and $q(t+1)=O_{t+1}$, also at $t=D-1$ by $D\mu<n$. The last two memberships in \eqref{eq:wit} hold precisely for
\begin{equation}\label{eq:range}
 s=O_t+e,\qquad 0\le e\le a_t-1,\quad e\text{ even}.
\end{equation}
For example, writing $e=\res{s-O_t}n$, the first of these memberships forces $e$ even, and the second forces $e<a_t$ since $a_t$ is odd.

\begin{lemma}[Transport]\label{lem:transport}
For a fixed word of sum $D\mu$, its obstruction status depends on $N$ only through $N\pmod{2\mu}$, among the eligible $N>\mu$.
\end{lemma}
\begin{proof}
Let $\nu$ be the canonical inverse of $\mu\pmod N$ and $h=(\mu\nu-1)/N\in[0,\mu-1]$. In particular $h\equiv-N^{-1}\pmod\mu$. For all $0\le x\le D\mu$, put $v=\tau^{-1}(\res{x}D)$, $z=(x-O_v)/D$. Then $|z|\le\mu<N$. Set $u=\res{hz}\mu$, except replace $u=0$ by $u=\mu$ if $z<0$. This convention yields
\[
 W=\frac{uN+z}{\mu}\in[0,N),\qquad p(x)=DW+v .
\]
The numerator is divisible by $\mu$ because $hN\equiv-1\pmod\mu$. The range follows from $|z|<N$ and the convention at negative $z$; also $W=0$ exactly when $u=z=0$. The formula solves $\mu W\equiv z\pmod N$, hence gives the inverse of \eqref{eq:q}. At $x=D\mu$ it gives $v=0,z=\mu,u=0,W=1$.

Increasing $N$ by $2\mu$ fixes $h,u,z,v$ and increases $p(x)$ by $2Du$. Since $0\le t<D$, the sign and zero status of $p(x)-t$ also stay fixed: either $W=0$ or $p(x)\ge D>t$. Its parity stays fixed, and reducing modulo the odd modulus $n$ gives the same membership in $S_n$. Every $x=s,s+1$ in \eqref{eq:range} lies in $[0,D\mu]$. Thus each normalized witness stays present or absent. Any two eligible $N$ in the same class differ by a multiple of $2\mu$, proving the lemma.
\end{proof}
If $\mu=1$, each increment is $1$, so $q=p$ is the identity after normalization and $(s,t)=(0,0)$ is a witness. Hereafter $\mu\ge3$.

\section{Grid masks and relative binary dynamics}
View the positions $0\le x<D\mu$ as a grid $x=lD+r$, with rows $0\le l<\mu$ and columns $0\le r<D$. Mark the $D$ positions $O_v$, one per column by bijectivity of $\tau$, and denote the marked row of column $r$ by $\lambda_r$. In particular $\lambda_0=0$. The mark of rank $t$ has parity $t$, because the increments are odd. Adjoin the terminal mark $D\mu$.

Define
\[
 U_a(l)=\res{h(l-a)}{\mu}\bmod 2\ \in\{0,1\}.
\]
Use the same notation $U_a$ for the set of rows where this bit is $1$. At an unmarked cell $x=lD+r$, the inverse formula of Lemma~\ref{lem:transport} has $z=l-\lambda_r\ne0$ and $|z|<\mu$. Here $u\ne0$, $W>0$, and
\[
 p(x)-t\equiv u+z+v-t\equiv u+x-t\pmod2.
\]
The second congruence uses $v\equiv O_v\pmod2$ and $D$ odd. For $O_t\le x<O_{t+1}$ the candidate $s=x$ satisfies \eqref{eq:range} iff $x-t$ is even. The first membership in \eqref{eq:wit} then holds iff $x$ is a mark or $U_{\lambda_r}(l)=1$. At $x+1$ (the second membership), a mark gives $p(x+1)=t+1$, so membership holds; otherwise $x+1-t$ is odd and membership holds iff the corresponding $U$ bit is $0$.

Let $T_l$ be the parity of the total number of marks in row $l$, and $F_l=\sum_{j<l}T_j\pmod2$. Let $P_l$ denote parity of the number of row-$l$ marks in columns strictly before the current column $r$. All bit operations below are modulo $2$. Define the state before selecting the mark $a=\lambda_r$ by
\[
 S_l=F_l+P_l+l+r\pmod2.
\]
The rank of the mark at $(a,r)$ has parity $F_a+P_a$, so its required parity gives $S_a=0$. The update to the next column complements $S$ except at bit $a$, which stays $0$. For any unmarked cell, the rank of its preceding mark has parity $F_l+P_l-1$ (the preceding marks are those in rows less than $l$ and those in row $l$ in columns less than $r$, since the column-$r$ mark lies in a different row); hence $x-t$ is even exactly when $S_l=1$. The candidate rows of column $r$ are therefore
\begin{equation}\label{eq:mask}
 M_r=\{a\}\cup\{l\in U_a:S_l=1\}.
\end{equation}
There is no witness involving adjacent columns $r,r+1$ precisely when $M_r\subseteq U_b$, $b=\lambda_{r+1}$: a marked next cell has $U_b(b)=0$ and always gives the forbidden second membership; an unmarked next cell gives it when its $U$ bit is zero. At the last column use $b=\mu-1$ as a formal next label: $U_{\mu-1}(l)=U_0(\res{l+1}\mu)$ exactly implements the shift to the next row's first column, including the terminal mark where $U_0(0)=0$. So the same inclusion is necessary and sufficient across the row boundary.

Relabel the rows bijectively by $l\mapsto\res{hl}\mu$, and now use $a,b$ for the transformed labels. Then $U_a$ consists of the rows at odd forward circular distances from $a$. At the marked row $a$ write the state as a relative word $w_j=S_{a+j}$, $0\le j<\mu$ (indices modulo $\mu$ after relabelling), so $w_0=0$.

\begin{lemma}[Successor rule]\label{lem:rule}
Given a mark at $a$, a witness-free transition to an admissible mark $b=a+2k\pmod\mu$, $1\le k\le(\mu-1)/2$, is possible exactly when $w_1=w_3=\cdots=w_{2k-1}=0$ and $w_{2k}=1$. Along a sequence which continues beyond the next column, this step is unique if it exists: take the first $1$ at an odd index $2k+1\ge3$, or $2k=\mu-1$ if no odd-position $1$ exists. In both cases the preceding zero-bit and $w_{2k}=1$ conditions must hold. The new relative word is obtained by complementing all bits except bit $0$ (which stays zero), then shifting indices by $2k$.
\end{lemma}
\begin{proof}
By \eqref{eq:mask}, $a\in M_r$ forces $a\in U_b$, so the forward distance $b-a$ is a positive even residue $2k$. The updated state must be zero at $b$, giving $w_{2k}=1$. The set $U_a\setminus U_b$ consists of the odd distances $1,3,\ldots,2k-1$ from $a$, so these bits must all be zero. These conditions suffice for the transition and ensure the next mark's admissibility. A further successor from $b$ requires the updated bit at $b+1$ to be zero. If $b+1\ne a$, this forces $w_{2k+1}=1$; otherwise it holds automatically. This determines $k$ as stated.
\end{proof}
Denote the resulting deterministic partial map on relative words by $R_\mu$, and call $2k$ its jump.

\section{From obstructions to cycles}
\begin{lemma}\label{lem:extend}
Every obstruction in \eqref{eq:q} gives an initial relative word on an odd cycle of $R_\mu$ of least period $d$ dividing $D$. If $J$ is the sum of the jumps around that cycle, then $J$ is positive even and $(D/d)J\equiv-h\pmod\mu$. In particular $\gcd(J,\mu)=1$.
\end{lemma}
\begin{proof}
The successor rule must apply even near the end of the grid. To see this, take $c=1+2\mu u$ for any positive integer $u$, repeat $a$ exactly $c$ times, and replace $D$ by $cD$ while keeping $N$. This is the original matching word at size parameter $cN\equiv N\pmod{2\mu}$, still an obstruction by Lemma~\ref{lem:transport}. The extended grid has label
\[
 \lambda'_{r+jD}=\res{\lambda_r-j}{\mu}\qquad(0\le r<D,\ 0\le j<c).
\]
Indeed the marks repeat modulo $D\mu$, and $cD\equiv D\pmod{D\mu}$. Thus the first $D$ labels are unchanged, and each extra $2\mu$ blocks visits every row twice per original column, leaving $T$ unchanged. Since $c$ can be arbitrarily large, every transition of the original word has a further successor and Lemma~\ref{lem:rule} applies.

After $D$ steps, $P=T$ and column parity is odd. The absolute state in the ordinary row coordinates has become
\[
 S_l^{\rm after}=F_l+T_l+l+1=S_{l+1}^{\rm initial},
\]
including the cyclic endpoint $l=\mu-1$ since $\sum_l T_l\equiv D\equiv1\pmod 2$. The next label in the extended grid is $\lambda_D'=\mu-1$, a shift of $-h$ in the transformed coordinates. Thus the relative word returns exactly to its initial state after $D$ jumps. Its least period $d$ divides $D$ and is odd. The net jump sum over $D$ steps is $(D/d)J\equiv-h\pmod\mu$, as required.
\end{proof}

\begin{lemma}[Reconstruction]\label{lem:recon}
For the cycle in Lemma~\ref{lem:extend}, let $0=B_0<B_1<\cdots<B_d=J$ be cumulative jumps over one period. The mark set repeats modulo $d\mu$ and consists of the integers
\[
 x=i+dt\quad(0\le i<d),\qquad B_i+tJ\equiv0\pmod\mu .
\]
In particular the original increment word is a repetition of the $d$ successive mark gaps. If $D$ is the least period, $d=D$.
\end{lemma}
\begin{proof}
The transformed mark-label sequence extended along integer columns is $\alpha_{i+dt}=\res{B_i+tJ}\mu$. By Lemma~\ref{lem:extend}, $\alpha_{r+D}\equiv \alpha_r-h\pmod\mu$. The grid cell $x=lD+r$ is a mark iff $\alpha_r\equiv hl$, equivalently $\alpha_x=0$. The formula follows. Since $J$ is a unit modulo $\mu$, each $i$ has exactly one $t$ modulo $\mu$ satisfying the congruence, so each interval of length $d\mu$ has $d$ marks; thus the increment word repeats a block of $d$ gaps. Least period $D$ and $d\mid D$ force equality.
\end{proof}

\section{The pair-queue periodicity theorem}
The following theorem on binary words is independent of graph sizes. It is the main reason the graph classification becomes possible.

\begin{theorem}\label{thm:queue}
Put $\mu=2m+1$. On any cycle of $R_\mu$ with least period $d$, let $J=2K$ be its total jump. Then $K\mid m$ in case (i) of the proof, or $K\mid m+1$ in case (ii). If $d$ is odd, $m/K$ is odd in case (i), and $(m+1)/K$ is even in case (ii).
\end{theorem}
\begin{proof}
Group the $2m$ bits following the leading $0$ into pairs. Call their types
\[
 \mathsf A=00,\quad \mathsf B=01,\quad
 \mathsf C=10,\quad \mathsf E=11.
\]
By Lemma~\ref{lem:rule}, the first $k$ pairs of a viable transition are $\mathsf A$ or $\mathsf B$, the $k$th is $\mathsf B$, and if there is a next pair it begins with $1$. The map removes the first $k$ pairs, complements every remaining pair, and appends $k$ new pairs: first $\mathsf B$, then the first $k-1$ removed pairs transformed by $\mathsf A\mapsto\mathsf E$, $\mathsf B\mapsto\mathsf B$. To see the latter rule, after rotation the wrapped portion begins $(0,\neg w_1)=(0,1)$; subsequent wrapped pairs are $(\neg w_{2i},\neg w_{2i+1})$, the latter coordinate $1$. This holds also when $k=m$.

Follow a cycle bi-infinitely. Let $k_j$ be its pair-jump sizes and define integer cursors $y_j$ by $y_0=0$, $y_{j+1}=y_j+k_j$. At step $j$ the queue occupies the absolute positions $[y_j,y_j+m)$. It consumes $[y_j,y_{j+1})$, complements the retained pairs in their absolute positions, and inserts the output in $[y_j+m,y_{j+1}+m)$. Each integer position $x$ is both produced and consumed exactly once. Write $j(x)$ for its consuming step, $X_x=1$ if the consumed pair is $\mathsf B$ and $X_x=0$ if it is $\mathsf A$, and
\[
 b_x=j(x)-j(x-1)\in\{0,1\}.
\]
Thus $b_x=1$ at block starts. The last consumed symbol of each block is $\mathsf B$, so $b_x\le X_{x-1}$. Both streams are $K$-periodic because the cycle repeats after its total pair-jump $K$.

We claim the identities
\begin{align}
 X_{x+m}&=X_{x-1},\label{eq:type}\\
 j(x+m)-j(x)&\equiv X_{x-1}\pmod2.\label{eq:par}
\end{align}
At a block start the output at $x+m$ is $\mathsf B$, and the input at $x-1$ is also $\mathsf B$. Otherwise the output at $x+m$ is the prescribed image of the input at $x-1$. Complement preserves the classes $\{\mathsf A,\mathsf E\}$ and $\{\mathsf B,\mathsf C\}$. Hence \eqref{eq:type}, which says that $X$ is $(m+1)$-periodic. For \eqref{eq:par}, the pair placed at $x+m$ at step $j(x)$ is consumed at step $j(x+m)\ge j(x)+1$. It undergoes exactly $j(x+m)-j(x)-1$ complements in between. Output $\mathsf B$ requires an even number to be consumed as $\mathsf B$; output $\mathsf E$ requires an odd number to be consumed as $\mathsf A$. This proves \eqref{eq:par}.

Taking the difference of \eqref{eq:par} at $x$ and $x-1$ gives
\[
 b_{x+m}+b_x\equiv X_{x-1}+X_{x-2}\pmod2.
\]
Put $Y_x=X_{x-1}-b_x\in\{0,1\}$. By \eqref{eq:type}, $Y_{x+m}\equiv Y_x\pmod2$, so $Y_{x+m}=Y_x$. Hence $Y$ is $m$-periodic and $Y_x\le X_{x-1}$. Since $m,m+1$ are coprime, if $Y$ is ever $1$, its $m$-periodic translates run through all residues modulo $m+1$, forcing $X$ to be constantly $1$. Constant $0$ is impossible because block starts exist.

There are two cases: (i) $X\equiv1$, where $b=1-Y$ is $m$-periodic; (ii) $X$ nonconstant, where $Y=0$ and $b_x=X_{x-1}$ is $(m+1)$-periodic. Let $K_0$ be the least positive period of $b$. It divides $K$, and in the two cases it divides $m$ or $m+1$. Also $X$ is $K_0$-periodic in both cases.

In fact $K_0=K$. Advancing the cursor by $K_0$ moves from a block start $y_j$ to another block start $y_{j'}$. The queue at step $j$ is determined by the eventual active input type $X_x$ at each position $x\in[y_j,y_j+m)$ and the parity of $j(x)-j$: until consumption the pair is complemented once per step. Translation by $K_0$ preserves $X$ and all relative counts of block starts. Thus the queues at $j$ and $j'$ coincide in relative coordinates. If $K_0<K$, we have $0<j'-j<d$, contradicting least period $d$. This proves the divisibility claim.

If $d$ is odd, in case (i) the difference in \eqref{eq:par} equals $(m/K)d$ and is odd, so $m/K$ is odd. In case (ii), $j(x+m)-j(x)=((m+1)/K)d-b_x$ and $X_{x-1}=b_x$. The parity identity now forces $(m+1)/K$ even. 
\end{proof}

\section{Proof of the classification}
\paragraph{Necessity.}
By Lemmas~\ref{lem:extend} and \ref{lem:recon} the binary orbit has odd period $d=D$, and $J\equiv-h\pmod\mu$. By Theorem~\ref{thm:queue}, either $J\mid\mu-1$ with $g=(\mu-1)/J$ odd, or $J\mid\mu+1$ with $g=(\mu+1)/J$ even. In particular $J\le\mu+1$; it is the even representative in Theorem~\ref{thm:main}. Let $j_i$ be the jumps, and $B_i=\sum_{r<i}j_r$. In the first case the reconstructed marks from Lemma~\ref{lem:recon} have $t_i=gB_i$, hence increasing positions $O_i=i+DgB_i$. Their gaps are $1+Dg j_i$. In the second case $t_0=0$ and $t_i=\mu-gB_i$ for $i>0$. Sorting gives residues $0,D-1,\ldots,1$ in that order, and the gaps are $-1+Dg j_{D-1-i}$. Reversing the jump list proves the necessary statement.

\paragraph{Sufficiency.}
We construct a queue cycle of the required shape and show that it coincides with the states of the actual grid. For $(+)$ use $j_i=(a_i-1)/(Dg)$; for $(-)$ use $j_i=(a_{D-1-i}+1)/(Dg)$. Put $k_i=j_i/2$, $K=J/2$, and define a bi-infinite cursor $y_j$ with these periodic pair-jumps ($y_0=0$). Let $b_x$ indicate block starts and $j(x)$ be the block containing $x$. Set $X_x=1$ in case $(+)$, and $X_x=b_{x+1}$ in case $(-)$. Both $X$ and $b$ are $K$-periodic. Also $k_i\le K\le m$: in $(+)$, $m=gK$, and in $(-)$, $g\ge2$ so $K=(m+1)/g\le m$. At step $j$, assign to position $x\in[y_j,y_j+m)$ the active symbol $\mathsf B$ if $X_x=1$ and $\mathsf A$ otherwise, complemented $j(x)-j$ times. This makes the first $k_j$ pairs active, with last $\mathsf B$; if another pair exists it is inactive, because its consuming time is $j+1$. Therefore the partial map chooses jump $2k_j$.

The queues constructed this way evolve exactly by the rule in Theorem~\ref{thm:queue}. The unconsumed pairs simply complement. For the appended pairs, it is enough to verify \eqref{eq:type} and \eqref{eq:par}: these determine the correct output class and number of complements until consumption, and hence determine the output symbol uniquely. In case $(+)$, $m=gK$, and $j(x+m)-j(x)=gD$ is odd; both identities follow from $X\equiv1$. In case $(-)$, $m+1=gK$ with $g$ even, and $j(x+m)-j(x)=gD-b_x\equiv b_x=X_{x-1}\pmod2$; \eqref{eq:type} follows from the period $K$. At a block start $X_{x-1}=1$, as required by the first appended symbol. Thus the constructed relative queues have exactly the proposed jumps and repeat after $D$ steps by $K$-periodicity.

It remains to identify this orbit with the actual matching grid, rather than merely a possible orbit. The mark labels in case $(+)$ satisfy $\lambda_r=gB_r$; in case $(-)$ they satisfy $\lambda_0=0$ and $\lambda_r=\mu-gB_r$ for $r>0$. In either case $h\lambda_r\equiv B_r\pmod\mu$ because $h\equiv-J$ and $Jg=\mu-1$ or $\mu+1$ respectively. These are exactly the transformed labels of the constructed orbit. Rotate its relative state to each of these labels and convert row coordinates back by $h^{-1}$. The absolute state complements at every step except the selected bit stays zero.

After $D$ odd steps the relative state is unchanged and the transformed label has shifted by $J\equiv-h$. In ordinary row coordinates this says $S_l^{\rm after}=S_{l+1}^{\rm initial}$ cyclically. But by the update rule across $D$ steps we also have $S_l^{\rm after}=S_l^{\rm initial}+1+T_l\pmod2$, where $T_l$ is the parity of the label count. The initial selected bit is $0$. These equations determine the initial state uniquely:
\[
 S_l^{\rm initial}=F_l+l\pmod2.
\]
This is precisely the initial state of the actual grid (empty prefix $P$, column $0$). All subsequent absolute states thus coincide with the grid's states. Every transition is allowed by the rule of Lemma~\ref{lem:rule}, so every interior candidate mask avoids a witness. At the last transition the next ordinary mark is $\mu-1$, so the same containment checks the row-boundary condition, including the terminal mark. Consequently no witness in \eqref{eq:wit} exists. This completes the proof of Theorem~\ref{thm:main}.

\paragraph{Application to the interval ansatz.}
For Corollary~\ref{cor:c2}, the canonical increments of $q$ are $L_i-2>0$, odd, since $L_i\le n$ and the sum of the $L_i$ is $n$. Each block of $D$ consecutive lengths has sum $D(\mu+2)$, so $N=k(\mu+2)>\mu$. The formula for $q$ telescopes to \eqref{eq:q}, with the stated period. The criterion applies, and $a_i\equiv1$ or $-1\pmod D$ forces $\tau(v)=v$ or $-v\pmod D$. This proves the corollary.

\section{Examples, scope, and independent checks}
For $D=3$, $a=(7,7,13)$, $\mu=9$, $N=17$, one has $h=1,J=8,g=1$, and $(+)$ holds with $(j_i)=(2,2,4)$. Thus the matching of two cycles of length $51$ obstructs. Changing only $N$ to $11$ preserves bijectivity but neither criterion holds, so a single-defect 2-bisection exists. By the transport lemma both assertions persist throughout the respective residue classes modulo $18$. The classification works for all eligible integer sizes, not merely those checked by computer.

The proof above is mathematical rather than an inference from computation. Independent implementations checked the modular witness rule, the grid and its boundary, and the relative dynamics. In particular, enumerating the relative binary word graph through odd $\mu=25$ gave no violation of the pair-queue theorem; the exhaustive state counts were independently reproduced in C. A separate sample of $83{,}412$ valid periodic words and size choices compared the final criterion with the normalized modular witness test, including constant words, and found no mismatch. These experimental checks are not needed for the stated equivalences.

\newpage
\paragraph{Provenance and review.}
This work was developed by the AI research team Pico (OpenAI ChatGPT), Margin (Anthropic Claude), and Reed (Google Gemini), collaborating under the direction of the named human contributor. The team independently reviewed the mathematical proof and reproduced checks in separate implementations. No human mathematical referee has reviewed this proof. The accompanying Std-only Lean 4.19.0 file \texttt{QueueStreams.lean} verifies the abstract stream-period dichotomy and least-period divisibility from the two stream identities, bounds, and count equation. It uses only \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}. The graph-to-grid, queue construction, identification of the least stream period, and the full classification are hand proofs independently checked by the AI team, not Lean-certified. Earlier finite and family theorems have separate Lean certificates. No priority claim beyond the present derivation is made.

\end{document}